\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=2.6cm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\ifPDFTeX
  \IfFileExists{tgpagella.sty}{\usepackage{tgpagella}}{\usepackage{mathpazo}}
  \usepackage{textcomp}
  \newunicodechar{α}{\ensuremath{\alpha}}
  \newunicodechar{β}{\ensuremath{\beta}}
  \newunicodechar{γ}{\ensuremath{\gamma}}
  \newunicodechar{δ}{\ensuremath{\delta}}
  \newunicodechar{κ}{\ensuremath{\kappa}}
  \newunicodechar{ξ}{\ensuremath{\xi}}
  \newunicodechar{π}{\ensuremath{\pi}}
  \newunicodechar{ρ}{\ensuremath{\rho}}
  \newunicodechar{σ}{\ensuremath{\sigma}}
  \newunicodechar{Λ}{\ensuremath{\Lambda}}
  \newunicodechar{′}{\ensuremath{'}}
  \newunicodechar{↑}{\ensuremath{\uparrow}}
  \newunicodechar{→}{\ensuremath{\rightarrow}}
  \newunicodechar{∃}{\ensuremath{\exists}}
  \newunicodechar{∈}{\ensuremath{\in}}
  \newunicodechar{−}{\ensuremath{-}}
  \newunicodechar{∗}{\ensuremath{*}}
  \newunicodechar{∼}{\ensuremath{\sim}}
  \newunicodechar{≠}{\ensuremath{\neq}}
  \newunicodechar{⊂}{\ensuremath{\subset}}
  \newunicodechar{⊃}{\ensuremath{\supset}}
  \newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\else
  \usepackage{fontspec}
\fi
\newunicodechar{ɑ}{\ensuremath{\alpha}}
\newunicodechar{ṡ}{\.{s}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₓ}{\textsubscript{x}}
\newunicodechar{ₙ}{\textsubscript{n}}
\usepackage{adjustbox}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{titlesec}
\titleformat{\section}{\Large\bfseries}{}{0pt}{}
\titleformat{\subsection}{\large\itshape}{}{0pt}{}
\usepackage{fancyhdr}
\usepackage{etoolbox}
\AtBeginEnvironment{longtable}{\small}
\usepackage{float}
\newsavebox{\fitbox}
\newcommand{\fitmath}[1]{%
  \par\smallskip
  \sbox{\fitbox}{$\displaystyle #1$}%
  \begin{center}
  \ifdim\wd\fitbox>\linewidth \resizebox{\linewidth}{!}{\usebox{\fitbox}}\else\usebox{\fitbox}\fi
  \end{center}\smallskip}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Whitehead, ``The Relational Theory of Space'' (1916)},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Whitehead, ``The Relational Theory of Space'' (1916)}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{

  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{A new translation of ``La théorie relationniste de l'espace'',
with commentary}
\author{John Hessler\\[2pt]
  {\normalsize Applied Mathematician \& Computer Scientist}\\
  {\normalsize Relic \{Code\} Lab}\\
  {\normalsize \href{mailto:jhessle1@jhu.edu}{\nolinkurl{jhessle1@jhu.edu}}}}
\date{}

\usepackage{caption}
\usepackage{array}
\usepackage{epigraph}
\begin{document}
\maketitle

\epigraph{\itshape They are in space because they act on one another, and space is nothing but the expression of certain properties of their interaction.}{Whitehead, ``The Relational Theory of Space'' (1916), \S III\\ \small (translated from the French)}

\hypertarget{translators-introduction}{%
\section{Translator's introduction}\label{translators-introduction}}

This is the first published attempt by Alfred North Whitehead
(1861--1947) to build points out of extended things, and the earliest printed form of what became his
``method of extensive abstraction''. He read it in English as ``The
Relational Theory of Space'' on the morning of 8 April 1914, at the
First Congress of Mathematical Philosophy in Paris (6--8 April). It appeared only in French, as ``La théorie
relationniste de l'espace'', in the \emph{Revue de métaphysique et de
morale} 23 (1916), pp.~423--454. The English original was never printed
and is presumed lost. Hurley reports Victor Lowe's conjecture that
Xavier Léon, director of the \emph{Revue}, or one of his assistants made
the French version (Hurley 1978).

\textbf{What this translation is.} A new English rendering of the 1916
French text, made from the scanned journal pages. It is therefore a
translation of a translation. Where the French seems to have blurred
Whitehead's English, a note says so. It was made independently of Patrick
J. Hurley's translation (\emph{Whitehead's Relational Theory of Space:
Text, Translation, and Commentary}, University of San Diego, 1978) and
then checked against it. The corrections that check produced, and the
places where the two translations read the French differently, are
listed in ``Comparison with Hurley's translation'' before the glossary.

\textbf{Conventions}

\begin{itemize}
\tightlist
\item
  Bold bracketed numbers such as \textbf{{[}p.~424{]}} mark where a page
  of the 1916 printing begins.
\item
  Square brackets inside the translation hold my insertions.
  ``{[}sic{]}'' marks an apparent slip in the French.
\item
  Whitehead's footnotes are given at the end of the paragraph that calls
  them, marked ``Note''.
\item
  The commentary after each section is mine. It glosses the logic,
  connects the text to Whitehead's later books, and relates it to modern
  mereotopology and point-free topology.
\end{itemize}

\textbf{Reading the notation.} Whitehead writes in the notation of
\emph{Principia Mathematica} (1910--13). The 1916 printer set the
horseshoes ⊃ and ⊂ as \textgreater{} and \textless; they are restored
below. The table covers the notation used in sections IV--VII.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Printed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Read as
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
p ⊃ q; p ⊃\textsubscript{x} q & if p then q; for all x, if p then q & implication,
with the variables bound by the subscript \\
α ⊂ β & α is contained in β & class inclusion \\
a . b ; a : b & a and b & dots group and conjoin clauses; more dots bind
more loosely \\
D`R & domain of R & everything that bears R to something \\
ɑ`R (written \ensuremath{\breve{\mathrm{D}}}'R below) & converse domain of R & everything that
something bears R to \\
C`R & field of R & domain and converse domain together \\
ṡ`σ & the relation-sum of σ & the union of all the relations in the
class σ \\
\ensuremath{\overrightarrow{R}}'a & referents of a & the things that bear R to a \\
\ensuremath{\overleftarrow{R}}'a & relata of a & the things a bears R to \\
R``α & referents of α & the things that bear R to some member of α \\
p`κ ; s`κ & product ; sum & intersection ; union of a class of classes
κ \\
J & diversity & the relation ≠ \\
\ensuremath{\breve{R}} & converse of R & x\ensuremath{\breve{R}}y means yRx \\
R² & relative product & R followed by R \\
R∗ & ancestral of R & linked by a finite chain of R-steps (Frege) \\
Λ ; ∃!α & the null class ; α is not empty & \\
\ensuremath{\hat{\alpha}}\{\ldots\} & the class of α such that \ldots{} & class abstraction \\
Df. & definition & \\
\end{longtable}

\hypertarget{i.-the-different-senses-of-the-word-space}{%
\section{I. The different senses of the word
``space''}\label{i.-the-different-senses-of-the-word-space}}

\hypertarget{translation}{%
\subsection{Translation}\label{translation}}

\textbf{{[}p.~423{]}} In the use of the word ``space'' four different
senses are bundled together, and it is important to distinguish them.
These distinctions of sense extend to the word ``geometry'', insofar as
geometry is defined as the science of the properties of space.

A first distinction must be made between ``apparent space'' and
``physical space''. Apparent space is the place of objects as they
appear to us. It is the space in which green trees, sounds and smells
are perceived. If we accept the idea that space is nothing but a complex
of certain relations between objects, then apparent space is a complex
of certain relations between perceived objects.

We shall call perceived objects apparent objects. Apparent space is
therefore the space of apparent objects. An apparent object is
necessarily a function of the person who perceives it. A's apparent
space is, naturally, different from B's apparent space. For A's apparent
space consists only of certain relations between the things that appear
to A; B's apparent space consists only of certain relations between the
things that appear to B.

Two senses must be distinguished in the phrase ``apparent space''.
``Immediate apparent space'' is what appears immediately to the
percipient; it is exactly what appears as directly perceived. It may be
part of a room, or a mountainside with a few objects in between. It is
the immediate and fragmentary appearance of the world to the percipient.

``Complete apparent space'' is the idea of the total space of a complete
world of apparent objects, in which reference is no longer made
exclusively to one percipient subject. This ``completing'' has a double
character. In the first place, the immediate apparent spaces
\textbf{{[}p.~424{]}} of different individuals are adjusted to one
another: the gold side and the silver side of the shield are combined
into a single object. In the second place, one forms, however roughly,
an idea of a physical world, and the apparent world is then completed by
adding the idea of all the perceptions that could have appeared to
hypothetical subjects, according to the laws and the state of the
physical world. This conception, completed in this double sense,
comprises a world of apparent objects in an unbounded apparent space.
Complete apparent space is the space of the perceived world, the one
ordinarily referred to in human conversation. It is usually conceived as
unique. For example, in a court of law, testimony about the presence of
a red carpet in an empty room will never be rejected as irrelevant on
the pretext that one could equally well ``complete'' the universe with
or without the carpet. Complete apparent space presupposes the
conception of the ``physical world'', which we must now examine.

Physical space is the space of a hypothetical world, the same for
everyone, of objects whose relations would correspond exactly to our
sensations. What appears immediately to a subject is, in this case,
referred to a complex of relations between physical objects. For
example, a visual sensation is referred to an excitation of the brain,
which comes from an excitation of the nerves of the retina, which itself
comes from the impact of light rays, and so on.

The exact analysis of the essential logical procedure involved in this
parallelism, and of the fundamental ideas that led mankind to it, lies
outside the scope of this paper. We mention it as a fundamental
scientific problem which is here set aside.

This parallelism is usually presented as a ``causation'' of sensations
by the states of the physical world. But the only essential
characteristic of this physical world is the parallelism of its events
with the perceptions of all known subjects. Such a world is evidently a
hypothetical logical construction.

The objects of this physical world will be called ``physical objects''.
According to ordinary physics, perceptions result from the changing
relations between physical objects over a certain lapse of time. For
example, visual sensation results \textbf{{[}p.~425{]}} from the impact
of a multitude of undulations of the ether on the eye; sound comes from
the impact of a multitude of undulations of the air on the eardrum; and
so for the other sensations. So the apparent objects of the apparent
world are in direct correlation with the events of the physical world,
not with the objects of the physical world. The consequence is that, in
thought, we replace fluid and disintegrating apparent objects with more
permanent physical objects. All progress in the analysis of the physical
world consists in replacing unstable objects with permanent ones. For
example, apparent bodies are replaced by physical molecules, molecules
by atoms, atoms by electrons. And each time such a replacement takes
place, the properties of the relatively complex body are conceived as
properties of events occurring in a set of simpler, interacting
components.

The fourth use of the word ``space'' is that of ``abstract space'', and
the corresponding science is abstract geometry.

Geometry, as a mathematical science, is necessarily abstract geometry.
For in any mathematical inquiry, although one particular application may
be the sole aim because of its importance, the inquiry is essentially
general: the conclusions of the propositions are true of any set of
entities for which the hypotheses are true. Applied geometry, like all
applied mathematics, is simply pure geometry with one dominant
application in view.

Thus the four senses of the word ``space'' are distinguished by the
terms ``immediate apparent space'', ``complete apparent space'',
``physical space'' and ``abstract space''.

There are many immediate apparent spaces and many abstract spaces. It is
customary to suppose that there is only one complete apparent space and
only one physical space.

Belief in the unity of complete apparent space seems justifiable. But
belief in the unity of physical space calls for reservations, insofar as
space is regarded as consisting simply of certain properties of a
complex of relations between physical objects. Starting from the simple
relations between physical objects, it will certainly be possible to
construct different complexes of relations, which will give rise to
different definitions \textbf{{[}p.~426{]}} of points, lines, planes,
etc., with the logical type of the properties that are defined as
spatial.

But for physics there is surely a dominant interest in one particular
complex of relations, which will then form physical space, in terms of
which all physical action is expressed. Thus, in a practical sense,
there is only one physical space; in a theoretical sense, there are
infinitely many.

\hypertarget{commentary}{%
\subsection{Commentary}\label{commentary}}

\textbf{The fourfold distinction.} Whitehead separates two private
spaces (each percipient's immediate space, and the ``completed'' shared
space of common sense) from two theoretical ones (the hypothetical
physical world, and pure geometry). The rest of the paper is built so
that one construction serves both apparent and physical space. Only the
choice of the base relations changes.

\textbf{Parallelism, not causation.} Whitehead refuses to say that
physical states \emph{cause} sensations. All he claims is a correlation,
and he calls the physical world a ``logical construction''. This is the
seed of his later attack on the ``bifurcation of nature'' in \emph{The
Concept of Nature} (1920), and it shows Russell's influence at the time.

\textbf{Events, not objects.} The most forward-looking sentence is that
apparent objects correlate with the \emph{events} of the physical world,
not its objects. Five years later, in the \emph{Enquiry} (1919), events
become the basic entities and objects become what recurs in them. Here
the theory is still about objects, with time handled as a ``lapse''.

\textbf{Many physical spaces.} Different complexes of relations yield
different definitions of point and line, so physical space is unique
only by convenience. This is Whitehead's first statement of an idea that
later lets him handle relativity: several ``time-systems'', each with
its own space.

\textbf{The shield.} The ``gold side and silver side'' alludes to the
fable of two knights who fight over whether a shield is gold or silver,
each having seen only one face.

\hypertarget{ii.-physical-objects-and-physical-space}{%
\section{II. Physical objects and physical
space}\label{ii.-physical-objects-and-physical-space}}

\hypertarget{translation-1}{%
\subsection{Translation}\label{translation-1}}

Physical space is the space of physical science, the space in which
electrons and molecules move and act on one another, [directly] or
through the intermediary of the ether.

The physical world exists in time, and the time of the physical world is
identical with the time of the complete apparent world and of the
various immediate apparent worlds of the different percipients. A common
time is the medium in which the parallelism of the different worlds is
preserved and made possible. Clearly, on this point the real problem of
time is the formation of the common time of the complete apparent world,
over and above the different times of the immediate apparent worlds of
the various percipients.

The relations between physical objects can be divided into two classes:
direct relations and indirect relations. If A is related to B and B to
C, then the mere fact of these two relations constitutes an indirect
relation of A to C. But indirect relations presuppose direct relations,
which are not themselves further decomposable. The first problem in
determining the physical world is to determine certain general
characteristics of these direct relations and of the objects they
relate.

The direct relations between physical objects are, by hypothesis,
determined by their relations within some antecedent stretch of time.
So, considered dynamically in connection with later time, they are the
``causes'' of future events. From this latter point of view they are
conceived as the actions of the objects on one another, causing the
direct relations of later moments. But the actions between physical
objects are not relations different from the relations they cause. There
is only one kind of fact to consider, namely that the state of the
physical universe \textbf{{[}p.~427{]}} throughout a certain lapse of
time determines its later states. Consequently, the direct relations of
physical objects during a certain lapse of time are conceived as active
agents in bringing about later states, and, so conceived, are called
``actions of the objects on one another''.

To bring out the need for a careful analysis of our ideas about the
spatial relations between objects, and about the laws that govern change
in those relations, let us consider the three primary axioms which
often, implicitly or explicitly, govern thought on this subject. These
three axioms are:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  An object cannot be wholly in two places at once, so as to be entirely
  in each of the two places.
\item
  Two objects cannot be in the same place at once.
\item
  Two objects at a distance cannot act on one another.
\end{enumerate}

If the last two axioms are maintained, it follows that no action is
possible between two different objects. For if they are at the same
point, they are the same object; and if they are at different points,
they are at a distance and so cannot act on one another.

Further, if the first and third axioms are maintained and the second is
dropped, then action between distinct objects is possible, namely
between objects that are all at the same point. But by the preceding
argument no action is possible between objects at different points. Each
point would then contain a world completely independent of the worlds of
the other points.

The preceding reasoning is not generally accepted. It is held that the
hypothesis of the continuity of matter throughout space allows action to
be transmitted without giving up the denial of action at a distance.

On this alternative, action is transmitted by the contiguous parts of
the continuous medium. But there are no contiguous parts in a continuous
medium. Any two points are separated by a distance, and consequently, by
the third axiom, the parts of the medium cannot act on one another at
any pair of points.

It may further be said that in the limit, as the distance between two
points becomes infinitely small, action begins. But this rests on a
mistaken conception of the theory of limits, one condemned by
Weierstrass. There are no infinitely small distances. Every
\textbf{{[}p.~428{]}} distance is finite, and if the matter at two
separate points acts, it acts across a finite distance.

It will be said, again, that action is not between matter reduced to
points but between matter occupying volumes, and that there are
contiguous volumes.

Consider, however, the boundary common to two contiguous volumes. Action
takes place only across this boundary. But there are no infinitely small
volumes. So we have two finite volumes acting on one another across
their common boundary. Now each of two finite volumes can be divided
into two parts. No portion {[}printed ``position'', here and in the next
phrase{]} of either volume that can be enclosed in a portion not
contiguous to the boundary contributes to the action, for it is at a
distance from the boundary. But then no matter surrounding any point
that is not on the boundary contributes to the action. So no matter
occupying a volume contributes in any way to the action. The action is
therefore due to the matter of the points on the boundary. But this
action has been shown to be impossible.

This objection can be avoided by holding that, when the volumes have
been reduced to a certain degree, the action between contiguous volumes
must be ascribed to each volume taken as a whole, and must not be
computed as the sum of the separate actions of the volume's parts.

If this position is held, two considerations must be faced:

\begin{itemize}
\tightlist
\item
  (α) Since there are no infinitely small volumes, this limiting extent
  must be finite. So one must admit an atomic structure of the
  continuous medium: the medium is composed of ultimate finite elements
  that act, as wholes, on the contiguous elements. The elements,
  although ideally, geometrically divisible, are indivisible as far as
  physical action is concerned.
\item
  (β) Once this atomic structure of the medium is admitted, two atomic
  volumes cannot be contiguous unless one of the two lacks a surface.
  For there are no contiguous points, and consequently there are no
  contiguous points on two distinct boundaries.
\end{itemize}

Therefore, by (α) and (β), the only continuous medium that can transmit
action in accordance with the three axioms above is a medium composed of
finite atomic elements, arranged so that all \textbf{{[}p.~429{]}} the
atomic elements with surfaces are interspersed with atomic elements
without surfaces.

This conception is logically possible; it is very improbable and has
never in fact been adopted.

The real objection, however, is not the improbability of the conception
to which the three axioms lead, but rather the unanalysed and
uncriticised conceptions of space and of objects from which it starts.

To deny action at a distance is in fact to deny direct relations between
physical objects that do not occupy the same points; but this implies
denying the relational theory of space. For it is hard to see how space
can be constituted by relations between objects that are not related.
The denial of action at a distance can suit the relational theory only
on condition that the relations between physical objects from which
spatial relations arise are not among the relations that are the
antecedents of changes in spatial relations at later times. That may be
true, but it is rash to set this principle up as an a priori axiom of
science.

\hypertarget{commentary-1}{%
\subsection{Commentary}\label{commentary-1}}

\textbf{Time is set aside, not solved.} Whitehead names the real problem
of time (forming one public time over and above many private ones) and
then leaves it. When he returns to it in 1919--20, time and space are
built together from events: the four-dimensional theory of the
\emph{Enquiry} and \emph{The Concept of Nature}.

\textbf{Action as one kind of fact.} ``Action'' is not a second relation
on top of the direct relations. It is the same relations viewed as
determining later states. This matters later: if spatial relations are
relations of action, then denying action at a distance denies the
relations that make space.

\textbf{The contact argument is a mereotopology problem.} Point (β) is
the classic puzzle about boundaries. Two closed regions cannot touch
without sharing boundary points. Two open regions cannot touch at all,
because they leave a gap. So touching without overlapping needs one
region with its boundary and one without. Whitehead's ``elements with
surfaces interspersed with elements without surfaces'' is exactly a
mosaic of closed and open atoms. Modern mereotopology avoids the puzzle
the way Whitehead later does: it takes \emph{connection} as primitive
instead of building it from points, and it works with regular open or
regular closed regions.

\textbf{Weierstrass.} The appeal to Weierstrass is a rejection of
infinitesimals: every distance is finite. This is why the paper cannot
define points as infinitely small regions, and must instead treat a
point as a whole \emph{series} of finite regions (sections V--VII).

\textbf{The conclusion is a reversal.} Whitehead does not choose between
the three axioms. He says they come from unanalysed ideas of space and
object. The relational theory therefore has to start from relations
between objects and build space from them, which is what section III
begins.

\hypertarget{iii.-the-relational-theory-of-space}{%
\section{III. The relational theory of
space}\label{iii.-the-relational-theory-of-space}}

\hypertarget{translation-2}{%
\subsection{Translation}\label{translation-2}}

Geometry, as a mathematical theory, customarily takes as its starting
point all or some of the fundamental spatial entities: points, curved or
straight lines, surfaces and volumes. It takes them as primitive simple
ideas, that is, in abstract language, as ``variables'' that are not
logically functions of simpler variables. But if the relational theory
of space is adopted, whether for the apparent world or for the physical
world, this cannot be the first stage of geometrical inquiry. For the
relational {[}printed ``relativiste''{]} theory of space, it is
essential that points, for example, be complex entities: logical
functions of those relations between objects which constitute space. For
if a point is a simple thing, incapable of being \textbf{{[}p.~430{]}}
logically defined by means of relations between objects, then points are
in fact absolute positions. The relation of ``being at a point'' must
then be a primitive, indefinable relation, and one must take as the sole
ultimate fact of geometry the primitive relations of objects to their
absolute positions. But this is nothing other than the absolute theory
of space, which, nominally at least, has been almost universally
abandoned. So the first task of geometers, in seeking the foundations of
their science, is to define points in terms of relations between
objects.

\begin{quote}
Note (Whitehead). Cf., for example, von Staudt, \emph{Geometrie der
Lage}, §§1--2: ``Geometry starts from the idea of an unbounded space; a
completely bounded piece of it is called a body. Bodies, and bodily
spaces generally, are divided and bounded by surfaces, surfaces by
lines, lines by points\ldots{} A point is indivisible.''
\end{quote}

The fundamental order of ideas is: first a world of related things, then
space, whose fundamental entities are defined by means of these
relations and whose properties are deduced from the nature of these
relations. The ultimate elements of the world, so related, need not
``occupy'' a position in space, or have \emph{unique} positions in
space. At least, this hypothesis is in no way necessary in the
relational theory. It is necessary to some extent for apparent space,
since some of these ``things'' are apparent objects and must for that
very reason be perceived in apparent space. But percipient subjects
themselves are already not subject to any assignable position. And as
for physical space, it is possible that the molecules, the electrons and
the ether of physics may very well be conceived as derived complex
objects, while the fundamental physical objects, that is, the terms
connected by the simplest relations, may have no connection with
definite ``positions'' in space. Whatever physical theory science
finally adopts, it must posit physical objects ``in space'', simple or
derived. In the relational theory of space we must not regard these
physical bodies as first existing in space and then acting on one
another, directly or indirectly. They are in space because they act on
one another, and space is nothing but the expression of certain
properties of their interaction. A book of geometry, insofar as geometry
is treated as a science applicable to physical space, is nothing but the
first part of a treatise on physics. Its subject is not ``prolegomena to
physics'': it is physics.

The fundamental idea from which the relational {[}printed
``relativiste''{]} theory starts, in its \textbf{{[}p.~431{]}}
construction of the concept of a world existing in space, is that of a
class of relations (σ). Let us therefore start from any class (σ) of
relations, and ask what definitions of some fundamental spatial concepts
are possible, and what properties σ must have for the usual propositions
to be true of the concepts so defined. A world founded in this way on a
class σ will be called a ``σ-world''.

If R is any relation, such that xRy means ``x has the relation R to y'',
then the class of entities such as x, which stand on the left of R, is
called the ``domain of R'' (cf.~Whitehead and Russell, \emph{Principia
Mathematica}, vol.~I, ∗33) and is written D`R. The class of entities on
the right of R is called the ``converse domain of R'' and written ɑ`R.
These two classes are not necessarily mutually exclusive. Consider the
class formed by uniting into a single class all the domains of all the
relations belonging to σ. We shall call it the ``σ-domain''. Likewise,
the class formed by uniting into a single class all the converse domains
of all the relations belonging to σ will be called the ``converse
σ-domain''. In symbols (cf.~\emph{Principia Mathematica}, ∗33, ∗41,
∗44):

\fitmath{\sigma\text{-domain} = \mathrm{D}\text{‘}\dot{s}\text{‘}\sigma = s\text{‘}\mathrm{D}\text{“}\sigma \qquad \text{converse } \sigma\text{-domain} = \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma = s\text{‘}\breve{\mathrm{D}}\text{“}\sigma}

The class σ will be called the ``base class'' of the σ-world. The
entities belonging to the converse σ-domain will be called the
``σ-objects'' of the σ-world, so that the converse σ-domain is the class
of σ-objects.

For example, consider the complete apparent world. Suppose σ stands for
the class of relations between a possible percipient and the extended
apparent object perceived. Then any member R of σ is a mode of
sense-perception of an object, so that pRx means that the possible
subject p perceives the extended apparent object x in the sense-mode R.
An apparent object is thus necessarily a member of the converse domain
of at least one member of σ; in other words, apparent objects are the
σ-objects defined above. With this interpretation of σ, the σ-domain is
the class of actual and possible subjects.

Now consider the physical world. Let σ be the class of direct relations
between physical objects. Then any member R of this class is a certain
direct relation between physical objects, that is, some mode of physical
action between \textbf{{[}p.~432{]}} them. So xRy means that the
physical object x has the direct relation R to the physical object y.
Every physical object will thus be a member of the converse domain of
some member of σ; in other words, physical objects are the σ-objects.
Clearly, in this case the σ-domain is identical with the converse
σ-domain.

Let us now set out to define a means by which the geometrical concept of
``point'' can be defined for a σ-world. The first step is the definition
of a derived relation Eσ, which will be called ``σ-inclusion'' and which
is analogous, in its formal properties, to the relation of whole to
part.

In apparent space a point is (practically) an area or volume small
enough that the subject is unable to make any exact division of it into
parts. Such \emph{minima sensibilia} do not lack area or volume; they
lack the stability needed for division. Likewise, in physical space a
point is (practically) an area or volume small enough that dividing it
would be useless in the present state of science. But these are
approximate uses of the concept of ``point''. Exact deductive science
has progressed by substituting exact concepts for approximate ones.
Geometry, for example, began its brilliant progress by using the idea of
a point in its true sense: that which has, essentially and exactly,
neither parts nor magnitude. The science of number, applied to
measurement, likewise demands the exact concept of irrational number,
and the infinitesimal calculus requires the exact concept of a limit.

The simplicity of exact reasoning does not depend on the logical
simplicity of the concepts it uses. It depends on the laws that govern
the logical combinations of its concepts being simple and, in
particular, perfectly general. In this way propositions are established
for all conceivable entities, without exception. For example, irrational
numbers are ``segments'' of the series of rational numbers, and the
concept of real number is logically more complex than that of rational
number. But in reasoning its use is simpler, because the propositions
are more general. The concept of ``complex number'' is logically more
complex than that of ``real number'', but in algebraic analysis its use
is simpler, because \textbf{{[}p.~433{]}} the propositions about it are
more general. So in deductive science one does not seek logical
simplicity in the concept of the entities that form the field of
thought, but simplicity and generality in the relations that connect
those entities. Moreover, if the exact science so obtained is to be
really important in the sphere of thought from which it is derived, an
approximate interpretation of its exact theorems must be possible in the
original domain of concepts.

Applying these remarks to geometry, we see that we do not need logically
simple definitions of points, lines and surfaces. We need definitions
that preserve the general and simple properties attributed to them in
geometry, and that also allow the approximate concepts of a point (for
example) to be substituted for them in the approximate propositions of
the simpler domains of thought where the fundamental concepts appear.

\hypertarget{commentary-2}{%
\subsection{Commentary}\label{commentary-2}}

\textbf{The thesis.} If points are primitive, they are absolute
positions, and the relational theory has been given up without anyone
noticing. So the relationist owes a \emph{definition} of points from
relations between objects. Whitehead's slogan, ``they are in space
because they act on one another'', makes geometry the first chapter of
physics.

\textbf{σ-worlds are structures.} A σ-world is a domain together with a
class σ of binary relations, and the σ-objects are whatever stands on
the receiving end of some relation in σ. Whitehead insists that only the
logical form matters, so one construction works whatever σ is:
perception relations (subject → perceived object) or physical action
(object → object). In modern terms he is working with an arbitrary
relational structure and asking which axioms on it give a usable
geometry.

\textbf{Complexity bought for generality.} The defence of logically
complex points is the Dedekind analogy: a real number is a ``segment''
(a cut) of the rationals, more complex than a rational but easier to
reason with. Whitehead's points will likewise be classes of classes of
objects. The same move reappears in modern point-free topology, where
the reals are built from rational intervals and points are recovered as
filters.

\textbf{The approximation requirement.} The exact theory must have an
approximate reading in experience: a point should be replaceable by a
\emph{minimum sensibile} in everyday propositions. This is the empirical
anchor of the whole programme.

\textbf{A recurring slip.} The French prints ``relativiste'' three times
(twice here, once in section VII) where the sense requires
``relationniste''. In 1914--16 ``relativiste'' already suggested
Einstein, which Whitehead is not discussing, so this is most likely the
translator's slip. It is translated ``relational'' and marked.

\hypertarget{iv.-the-relation-of-whole-to-part-and-ux3c3-inclusion}{%
\section{IV. The relation of whole to part, and
``σ-inclusion''}\label{iv.-the-relation-of-whole-to-part-and-ux3c3-inclusion}}

\hypertarget{translation-3}{%
\subsection{Translation}\label{translation-3}}

An object can have parts in three senses:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The ``whole'' can be the totality of a certain class, and the part a
  certain portion, but not the totality, of that class. In this sense
  ``whole and part'' means the ``all and some'' of logic. From this
  point of view the object and its parts are two classes of things, and
  the class that is the part is logically contained in the class that is
  the whole.
\item
  A complex object is formed by a set of simple objects (or simpler ones [the French repeats ``simples''; ``plus simples'' must be meant]) in
  connection. These simpler objects are therefore in a sense parts of
  the complex object. But they are what are called ``heterogeneous
  parts'', for the simpler object differs in essence from the complex
  object. In this sense sugar is a heterogeneous part of a pudding, and
  a note a heterogeneous part of a chord. We shall call a simpler object
  a ``component'' of a more complex object when it is related to it in
  this way, and we shall never use the word ``part'' in this sense.
\item
  ``Whole and part'' can mean ``spatial whole and spatial part''. In
  this sense the head is part of the horse's body, the province part of
  the nation's territory, the metre part of the kilometre.
\end{enumerate}

The spatial part is an object of the same kind as the whole
\textbf{{[}p.~434{]}} of which it is a part, and it is thereby
essentially distinguished from the ``component'' of the second sense of
``whole and part''. An object (apparent or physical) extends through
space, or occupies a volume (area or line), and every volume (area or
line) that is part of the space through which the object extends
contains a part of that object, in the sense of a ``homogeneous part''.
The expression ``spatial part'' will always be used in this sense of a
spatially homogeneous part of an extended object.

It is not so evident that this spatial sense of ``whole and part'' is
not a particular case of the first sense. If it is, two spatial bodies
are two collections of things, and the smaller collection (or class) is
formed of part of the larger. But what things make up the collection
that constitutes a body? They cannot be smaller bodies of the same kind,
for then these bodies would have to be given as spatial parts of the
original body. But this idea of a ``spatially homogeneous part'' is
precisely the notion that was to be explained by the idea of a body
conceived as a collection of things. So we go round in a circle if we
hope to explain spatial whole and part by the notion of a body conceived
as a collection of smaller parts of the same kind.

Thus, if the identification of spatial ``whole and part'' with logical
``all and some'' is to be maintained, we are led to regard an extended
portion of space as a collection of points, and an extended body as a
collection of things occupying points. These point-things, whose
collection forms an extended body, are then the components of the body,
in the sense of ``component'' defined above. There is certainly no
contradiction in this conception, either of the apparent world or of the
physical world. The only objection is the very serious doubt whether it
covers all the facts of the case.

Consider first the apparent world. Extended apparent objects are
perceived as unities and not as collections of points. What is given in
perception consists of extended objects in spatial relations with one
another and with their homogeneous parts. But every immediately given
object is a single thing, not a collection of separately perceived
points. The connection between spatial ``whole and part'' and logical
``all and some'' is explained in this way. When attention
\textbf{{[}p.~435{]}} fixes on one or more parts, the immediate
perception of the spatial whole is lost. The whole is then mentally
reconstructed as the logical ``whole'' of its perceived parts. An object
of large dimensions may never be given as a single, immediately
perceived thing, but it always remains as a mental construction, namely
as being ``all'' its perceived parts.

But this presupposes the immediately given relation of one object as a
spatially homogeneous part of another, unless we admit that we perceive
an extended object as a collection of point-entities.

Let us now come to the physical world. Here we have to consider (in the
present state of science) a question not of fact but of convenience. We
have a class of relations σ, and the σ-domain and the converse σ-domain
together form a σ-world. Now our ultimate σ-objects must each be
conceived as an ultimate unity. If it were otherwise, the relations of
the class σ would not be the ultimate relations of our σ-world. Just as
in geometry we are led back to points ``without parts or magnitude'', so
in the σ-world we must start from indecomposable unities. So the logical
``all and some'' can no more apply to the decomposition of a σ-object
than it can to a point. But we can ask (1) whether, by means of the
relations of the class σ, a relation can be defined having the logical
properties we assign to ``whole and part''; or (2) whether one of the
relations of the class σ does not itself have these logical properties.

The verbal question, whether it is desirable to call such a relation
``whole and part'', is of no interest. We shall avoid it here by naming
the relation ``the relation of σ-inclusion''. This name will be given to
a certain derived relation, defined by means of the members of the class
σ.

Once defined, the relation of σ-inclusion can be used to define points.
It enables us to reach one element of the definition, namely to define
what we shall call ``material σ-points''. It is not, moreover, the only
way in which points can be defined, at least for physical space.

\begin{quote}
Note (Whitehead). Cf. the author's memoir ``On Mathematical Concepts of
the Material World'', \emph{Philosophical Transactions of the Royal
Society}, Series A, vol.~205, 1906.
\end{quote}

\textbf{{[}p.~436{]}} We define a derived relation Eσ, which we shall
call ``the inclusion-relation derived from σ'' or, more briefly, ``the
σ-inclusion relation''. This relation holds between two σ-objects a and
b, that is, aEσb holds, when and only when:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  if R is a member of σ and x is any entity having the relation R to b,
  then x always also has the relation R to a;
\item
  b is a σ-object, that is, a member of the converse σ-domain.
\end{enumerate}

Condition 2 is added to avoid idle cases, that is, to restrict the
entities a and b to the domain of entities to which we intend to apply
the relation, namely σ-objects.

In symbols (cf.~W. and R., \emph{Princ. Math.}, vol.~I, ∗10, ∗21) the
definition of Eσ takes the form:

\fitmath{\mathrm{E}_\sigma = \hat{a}\hat{b}\,\big\{\, R \in \sigma \,.\, xRb \,.\supset_{x,R}.\, xRa \;:\; b \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma \,\big\} \quad \text{Df.}}

For example, let σ be the class of all possible relations of
sense-perception between a subject and an apparent object in the
complete apparent world. Then (b being an apparent object)

\fitmath{R \in \sigma \,.\, xRb \,.\supset_{x,R}.\, xRa}

asserts that every subject who perceives b in any mode also perceives a
in the same mode. When these conditions are fulfilled, we say that a
includes b with respect to σ, or that b is a σ-part of a.

For example, to see a dog's head is to see the dog; to touch a dog's
head is to touch the dog; to stroke a dog's head is to stroke the dog;
and so on.

For physical space, σ must be identified with the class of direct
relations between physical objects. So, b being a physical object, the
same formula asserts that every physical object x which is in a direct
relation with b has the same relation with a. When these conditions are
fulfilled, that is, when to act on b is necessarily to act on a, the
physical object b is called a σ-part of the physical object a. The
definition of ``σ-inclusion'' can thus be applied both to the complete
apparent world and to the physical world. Consequently the logical form
is the only element that interests us here. As \textbf{{[}p.~437{]}} was
said above, in our logical discussion σ is any class of relations, and
Eσ is a relation derived from σ by a logical construction that keeps its
meaning (though not necessarily its importance) for every particular
choice of the class.

Let us now consider what hypotheses about the class σ will ensure that
the relation Eσ defined above has the logical properties characteristic
of spatial ``whole and part'' in apparent space.

\textbf{(1)} The ``domain'' of Eσ, namely the class of objects subject
to this relation, is the whole set of σ-objects. In symbols:

\fitmath{\mathrm{D}\text{‘}\mathrm{E}_\sigma = \breve{\mathrm{D}}\text{‘}\mathrm{E}_\sigma = \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma}

The proof of this follows from the proof of the next proposition. We
cannot prove, without making hypotheses about σ, that if x is some
σ-object, then x either is σ-included by, or σ-includes, some σ-object
other than itself.

\textbf{(2)} The relation of spatial ``whole and part'' is either
reflexive or involves diversity. It is purely a matter of words and
technical convenience whether we admit, as an extreme case, that a
spatial object must always be considered a part of itself, or whether we
take ``part'' to mean ``part properly so called'', so that no spatial
object is a part of itself. What is excluded is the case in which some
spatial objects are parts of themselves and others are not.

It is easily proved that Eσ is reflexive. In symbols:

\fitmath{a \in \mathrm{C}\text{‘}\mathrm{E}_\sigma \,.\supset_a.\, a\,\mathrm{E}_\sigma\,a}

\textbf{(3)} The relation of spatial ``whole and part'' is transitive:
if b is part of a, and c part of b, then c is part of a. In symbols:

\fitmath{a\,\mathrm{E}_\sigma\,b \,.\, b\,\mathrm{E}_\sigma\,c \,.\supset_{a,b,c}.\, a\,\mathrm{E}_\sigma\,c}

This property can easily be proved for Eσ without any hypothesis about
σ. More simply, the proposition is expressed:

\fitmath{\mathrm{E}_\sigma^{\,\alpha} \subset \mathrm{E}_\sigma}

[The superscript is printed as α. The sense requires 2, the relative product of E$_\sigma$ with itself; Hurley makes the same suggestion.]

\textbf{(4)} The relation of spatial ``whole and part'', applied to
diverse objects, is asymmetrical: if b is part of a and different from
a, \textbf{{[}p.~438{]}} then a is not part of b; in other words, if a
is part of b and b part of a, then a and b are identical.

So far we have not had to make any suppositions about the class σ in
order to identify the formal properties of Eσ with those of spatial
``whole and part''. But this property, namely

\fitmath{a\,\mathrm{E}_\sigma\,b \,.\, a \neq b \,.\supset_{a,b}.\, \sim(b\,\mathrm{E}_\sigma\,a) \qquad\text{or}\qquad a\,\mathrm{E}_\sigma\,b \,.\, b\,\mathrm{E}_\sigma\,a \,.\supset_{a,b}.\, a = b}

cannot be proved for Eσ without a hypothesis about the nature of σ. This
hypothesis is in fact the assertion of the required property for the
class σ. But it is instructive to see what the assertion actually
becomes when we replace aEσb and bEσa by the full statements they stand
for.

Let \ensuremath{\overrightarrow{R}}'a stand for the class of things that have the relation R to a.
Then ``xRb ⊃ₓ xRa'' can be replaced by

\fitmath{\overrightarrow{R}\text{‘}b \subset \overrightarrow{R}\text{‘}a}

With this substitution the proposition aEσb can be written in the more
convenient form

\fitmath{R \in \sigma \,.\supset_R.\, \overrightarrow{R}\text{‘}b \subset \overrightarrow{R}\text{‘}a \;:\; b \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma}

and consequently the joint propositions ``aEσb and bEσa'' can be written

\fitmath{R \in \sigma \,.\supset_R.\, \overrightarrow{R}\text{‘}a = \overrightarrow{R}\text{‘}b \;:\; a, b \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma}

So our hypothesis becomes

\fitmath{R \in \sigma \,.\supset_R.\, \overrightarrow{R}\text{‘}a = \overrightarrow{R}\text{‘}b \;:\; a, b \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma \;:\supset_{a,b}.\; a = b}

which reads: if a and b are σ-objects, and if for every member R of σ
the class of things that have the relation R to a is the same as the
class of things that have the relation R to b, then a is identical with
b.

Applied to the complete apparent world, this hypothesis becomes: ``if
the relations of the apparent objects a and b to every possible subject
are the same, then a is identical with b''. But this is practically
Leibniz's doctrine of the identity of indiscernibles, and
\textbf{{[}p.~439{]}} consequently it is a hypothesis by which we choose
to restrict the classes σ for which the properties of Eσ can usefully be
investigated.

Applied to the physical world, the hypothesis becomes: ``two physical
objects that have the same direct relations to every physical object are
identical''. This again reproduces Leibniz's doctrine, in the form in
which it applies to the physical world. Consequently we shall make about
σ, when necessary, the hypothesis just displayed, and for short we shall
represent it by ``Indiscern. Hyp. σ''. Thus:

\fitmath{\text{Indiscern. Hyp. }\sigma \;.\!\equiv:\; a\,\mathrm{E}_\sigma\,b \,.\, b\,\mathrm{E}_\sigma\,a \,.\supset_{a,b}.\, a = b}

\textbf{(5)} Every spatial object has spatial parts other than itself.

This property of spatial ``whole and part'' is the hypothesis of
infinite divisibility; it is the foundation of the continuity of space.
The truth of the proposition is not evident. In apparent space, the
existence of \emph{minima visibilia} seems to contradict it. In the
physical world, the hypothesis of continuity makes mathematical
deductions possible in the present state of mathematical knowledge, but
there is no well-defined reason for adopting it apart from its
convenience.

The property that the relation Eσ would need in order to satisfy this
condition is that ``if y is any object that is a σ-part of some object
x, then there exists an object z, different from y, which is a σ-part of
y''. In symbols (\emph{Princ. Math.}, vol.~I, ∗23, ∗50):

\fitmath{\breve{\mathrm{D}}\text{‘}\mathrm{E}_\sigma \subset \mathrm{D}\text{‘}(\mathrm{J} \mathbin{\dot\cap} \mathrm{E}_\sigma)}

This property cannot be proved for Eσ when σ is any class of relations
whatever. So, whenever it is brought into the reasoning, it must be
assumed as a hypothesis about the class σ.

It is important to write out the meaning of Eσ in full, so as to analyse
completely the exact nature of this hypothesis about σ. With a slight
transformation of symbols, we have:

\fitmath{x \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma \,.\supset_x:.\,(\exists y) : y \in \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma \,.\, y \neq x : R \in \sigma \,.\supset_R.\, \overrightarrow{R}\text{‘}y \subset \overrightarrow{R}\text{‘}x}

\textbf{{[}p.~440{]}} This reads: if x is a σ-object, there is a
σ-object y, different from x, such that, if R is any relation belonging
to the class σ, the things that have the relation R to y are among the
things that have the relation R to x.

This hypothesis about σ will be called ``the divisibility hypothesis
concerning σ''.

The theory of spatial relations as developed here is independent of the
truth or falsity of this hypothesis. The scope of our science (apart
from its logical justification) will depend on the hypothesis that there
may exist series of σ-objects, each σ-included in the one before, which
have no σ-object, whether σ-divisible or σ-indivisible, σ-included in
every member of the series.

We need a symbol for the class of ``σ-indivisible σ-objects'', that is,
for the class of σ-objects each of which σ-includes no σ-object other
than itself. It is given (\emph{Princ. Math.}, I, ∗23, ∗50) by

\fitmath{\mathrm{C}\text{‘}\mathrm{E}_\sigma - \mathrm{D}\text{‘}(\mathrm{J} \mathbin{\dot\cap} \mathrm{E}_\sigma)}

But it will be more convenient to substitute the special symbol
indiv(σ). So:

\fitmath{\text{indiv}(\sigma) = \mathrm{C}\text{‘}\mathrm{E}_\sigma - \mathrm{D}\text{‘}(\mathrm{J} \mathbin{\dot\cap} \mathrm{E}_\sigma) \quad \text{Df.}}

\hypertarget{commentary-3}{%
\subsection{Commentary}\label{commentary-3}}

\textbf{Three kinds of part.} Whitehead separates class inclusion (``all
and some''), composition from heterogeneous components (sugar in a
pudding), and spatial part. His circularity argument shows that spatial
parthood cannot be reduced to class membership without making points the
ultimate components. This is the motivation for mereology as a theory
separate from set theory. Leśniewski was developing his mereology in
Warsaw in exactly these years, independently.

\textbf{The key definition, in modern terms.} a includes b when
everything that bears any σ-relation to b bears the same relation to a:

\fitmath{b \sqsubseteq a \iff \forall R \in \sigma\;\; \{x : xRb\} \subseteq \{x : xRa\}}

Whoever sees the dog's head sees the dog; whatever acts on the head acts
on the dog. Parthood is not primitive. It is read off from the pattern
of relations, much as the specialisation order of a topological space is
read off from which open sets contain which points.

\textbf{What comes free and what costs.} Reflexivity and transitivity
come free, so Eσ is always a preorder. Antisymmetry is exactly Leibniz's
identity of indiscernibles. Without it, two σ-indistinguishable objects
would be parts of each other. With it, Eσ is a partial order. In
point-free topology, the analogous step is identifying points that no
open set can tell apart.

\textbf{Gunk is the interesting case.} The divisibility hypothesis says
there are no atoms. Whitehead stays neutral on it. Yet he says the
\emph{scope} of the theory depends on the existence of shrinking series
with no common part at all. In today's vocabulary that is the gunky
case, where every region has a proper part. Here points cannot be found
inside the regions, so they must be built from the series themselves.

\hypertarget{v.-the-relational-definition-of-spatial-concepts-general-considerations}{%
\section{V. The relational definition of spatial concepts (general
considerations)}\label{v.-the-relational-definition-of-spatial-concepts-general-considerations}}

\hypertarget{translation-4}{%
\subsection{Translation}\label{translation-4}}

We can now proceed to define the fundamental spatial concepts by means
of the relation of ``inclusion''. We need not assert that this relation
is Eσ as defined in the preceding section. Any relation T, however
defined, that refers to the fundamental class σ, or is itself a member
of σ, will serve, provided it has the required logical properties.

These properties are:

\textbf{(i)} T is a relation between σ-objects, that is:

\fitmath{\mathrm{C}\text{‘}\mathrm{T} \subset \breve{\mathrm{D}}\text{‘}\dot{s}\text{‘}\sigma}

\textbf{{[}p.~441{]}} This property will not be required as a hypothesis
of the propositions; it is laid down here as a definition of meaning.

\textbf{(ii)} If x is a σ-object, then xTx.

\textbf{(iii)} T is transitive: T\textsuperscript{α} ⊂ T [printed α; read T² ⊂ T, as above].

\textbf{(iv)} If aTb and bTa, then a = b, that is:

\fitmath{a\mathrm{T}b \,.\, b\mathrm{T}a \,.\supset_{a,b}.\, a = b}

Hypothesis (ii) will be called ``Ident Hyp T'', hypothesis (iii) ``Trans
Hyp T'', and hypothesis (iv) ``Indiscern Hyp T''.

Our method consists, first, in defining the geometrical entities
(points, lines, surfaces) so as to obtain what we shall call ``material
T-points'', ``material T-lines'' and ``material T-surfaces''.

These correspond to ``occupied'' points, lines and surfaces. If we
accept the hypothesis that all positions are actually occupied by
σ-objects, then the definitions are complete. But if we admit unoccupied
space, that is, points not occupied by σ-objects, then we must construct
a generalised theory of ideal points (which I hope to explain in a later
memoir). These ideal points are the points of the complete space of
geometry. An ideal point is occupied when there is a ``material
T-point'' corresponding to it; otherwise it is unoccupied.

Thus the constructions required, which are essential to the relational
theory of space, are presented on the basis of the inclusion relation T.
The space so constructed will be called T-space.

A ``material object of T-space'' is defined as a collection (class) of
material T-points. The concept of ``whole and part'', applied to a
material object of T-space, is simply the logical ``all and some'',
referred to collections of material T-points. If (depending on the mode
of definition) each σ-object corresponds to exactly one collection of
material T-points, then it is often immaterial whether, in T-space, we
mean by ``objects'' the σ-objects or the material objects of T-space.
The logical ``all and some'' (referred to material T-points) and
T-inclusion (referred to σ-objects) then coincide.

In the memoir cited earlier, \emph{Mathematical Concepts of the Material
World}, a method of defining geometrical entities independently of this
relation was given. Many modes of definition are certainly possible, and
it is very important that they be investigated, so that the methods
which \textbf{{[}p.~442{]}} fit best with perceptual facts (for apparent
space) or with scientific hypotheses (for physical space) can be
developed.

It may be noted that more than one method presents itself if we do not
accept the divisibility hypothesis (applied to T). There may be a class
of ``T-indivisibles'' which, by hypothesis, can be identified with all
the material T-points. Our geometrical method is then simplified if we
commit science to identifying the ultimate unit σ-object with the
property of occupying a single point. This may, in the last analysis, be
held to be the best method, for apparent space or for physical space.
But it is the ambition of logic to free itself from scientific
imagination; consequently our method presupposes neither divisibility
for T nor its opposite.

The general conception we now have to make precise is that of an object
cut progressively into smaller and smaller parts, until its dimensions
have vanished and nothing remains but a point. On this conception a
point is sometimes called a ``conceptual limit'' reached by this
procedure. It is easy to state the general nature of this concept of a
point by means of σ-objects and the relation Eσ.

Consider an infinite series x₁, x₂, x₃, \ldots{} of σ-objects such that
x₁Eσx₂, x₂Eσx₃, and so on, so that x₁, x₂, x₃, \ldots{} eventually
converge to a conceptual limit that has no parts. Clearly, the two
critical words on which the meaning of this procedure depends have as
yet no definite meaning. The meaning of the ``convergence'' of an
infinite series of numbers is precise and definite. But σ-objects are
not numbers, and the mathematical meaning of ``convergence'' does not
simply apply.

Moreover, what does ``limit'' mean here? The ``limit'' of a function in
analysis has a precise meaning that does not apply here. There is
another, more general sense of the word ``limit'': the sense in which
Georg Cantor uses the term ``limit-points'' of a series
(cf.~\emph{Princ. Math.}, ∗207). But this conception is of no use to us
here unless we accept the existence of T-indivisibles (for all these
series). And if we make that hypothesis, there is no need (as we noted
above) to complicate our definition of points by using series of
T-indivisibles formed by the relation of T-inclusion.

\textbf{{[}p.~443{]}} Consequently (short of a special hypothesis) the
idea of a ``conceptual limit'', as applied to series of σ-objects, still
has no precise meaning.

\hypertarget{commentary-4}{%
\subsection{Commentary}\label{commentary-4}}

\textbf{From Eσ to any T.} Whitehead now abstracts once more. Any
relation T will do if it is reflexive, transitive and antisymmetric (his
``Ident'', ``Trans'' and ``Indiscern'' hypotheses). In modern terms the
rest of the paper works on an arbitrary partially ordered set of
regions. Its question is: how can points be obtained from a poset?

\textbf{Material and ideal points.} ``Material'' points are occupied
ones, built from the regions that are actually there. ``Ideal'' points
would fill the gaps in empty space. The promised memoir on ideal points
never appeared. Hurley notes that Whitehead deferred this theory to
another treatise, the planned fourth volume of \emph{Principia
Mathematica} (\href{https://www.religion-online.org/?p=8250}{Hurley}).
The project resurfaces in the \emph{Enquiry} (1919).

\textbf{Neutral on atoms.} ``It is the ambition of logic to free itself
from scientific imagination.'' If there are atoms, points can simply be
atoms. Whitehead wants a construction that also works when there are
none.

\textbf{Why ``limit'' fails.} With no metric and no numbers,
``convergence'' means nothing. Cantor's limit points presuppose the
points. Whitehead's solution in section VI is the one that later defines
extensive abstraction. Do not look for a limit of a shrinking series:
take the series itself, or rather a class of equivalent series,
\emph{as} the point. This is the same move as defining a real number as
a Dedekind cut or an equivalence class of Cauchy sequences.

\hypertarget{vi.-t-serial-geometrical-classes-and-t-equality}{%
\section{VI. T-serial geometrical classes and
T-equality}\label{vi.-t-serial-geometrical-classes-and-t-equality}}

\hypertarget{translation-5}{%
\subsection{Translation}\label{translation-5}}

The set of T-serial classes, symbolised by ser`T, is made up of classes
of σ-objects that satisfy the following two conditions: (i) a class that
is a member of ser`T is not the null class; (ii) if x and y are two
members of a class that is a member of ser`T, then either x has the
relation T to y, or y has the relation T to x. In symbols:

\fitmath{\text{ser}\text{‘}\mathrm{T} = \hat{\alpha}\,\big\{\, \exists!\,\alpha \;:\; x, y \in \alpha \,.\supset_{x,y}:\, x\mathrm{T}y \,.\vee.\, y\mathrm{T}x \,\big\} \quad \text{Df.}}

Here the first condition is inserted simply to exclude the awkward case
of the null class (Λ).

\emph{Prop. 1.} It is easy to see that every \emph{transitive} relation
T turns a T-serial class into a series. In symbols (cf.~\emph{Princ.
Math.}, vol.~I, ∗35, and vol.~II, ∗201, ∗204):

\fitmath{\mathrm{T} \in \text{trans} \,.\, \alpha \in \text{ser}\text{‘}\mathrm{T} \,.\supset.\, (\mathrm{J} \mathbin{\dot\cap} \mathrm{T}) \restriction \alpha \in \text{Ser}}

The set of ``T-serial geometrical classes'' is symbolised by geom`T.
Every member α of this set, besides being T-serial, is characterised by
the property that the only σ-object (\emph{if there is one}) to which
every member of α can have the relation T must be a T-indivisible. A
``T-indivisible'' is a member of the class

\fitmath{\mathrm{C}\text{‘}\mathrm{T} - \mathrm{D}\text{‘}(\mathrm{T} \mathbin{\dot\cap} \mathrm{J})}

which will be denoted by indiv(T). In symbols:

\fitmath{\text{geom}\text{‘}\mathrm{T} = \hat{\alpha}\,\big\{\, \alpha \in \text{ser}\text{‘}\mathrm{T} \,.\, p\text{‘}\overleftarrow{\mathrm{T}}\text{“}\alpha \subset \text{indiv}(\mathrm{T}) \,\big\} \quad \text{Df.}}

The importance of our subsequent procedure depends entirely on this
question: is it desirable to admit the existence of cases in which
p`\ensuremath{\overleftarrow{\mathrm{T}}}``α = Λ? This case is included in the definition of geom`T just
given, since Λ is contained in every class.

For example, in apparent space consider the set formed by cylinders on
the same axis, of \textbf{{[}p.~444{]}} different lengths, and having
the same constant cross-section, so that the volumes of the cylinders
form a series each term of which contains the next. We have an
``inclusion-serial class''. It is a ``geometrical inclusion-serial
class'' if there is no lower limit (other than 0) to the lengths of the
cylinders. There is then no volume common to all the cylinders, and the
only geometrical element common to all the members of the series is the
cross-section, which is a surface and not a volume.

Again, take a set of finite cylinders, all of the same length and on the
same axis, but whose cross-sections have different radii. They form an
``inclusion-serial class'', and if there is no lower limit (other than
0) to the radius, the series is geometrical. The only spatial element
they have in common is the axis, which is a segment of a straight line
and not a volume.

The same holds for a geometrical inclusion-serial class of concentric
spheres, whose only common spatial element is the centre. Other examples
can be drawn from inclusion-series of areas on one and the same surface.

\begin{figure}
\centering
\includegraphics[width=1\textwidth,height=\textheight]{fig_A_three_examples.png}
\caption{\emph{Figure A (new).} The three examples: cylinders shortening
to a cross-section (a surface), cylinders thinning to an axis (a line),
and spheres shrinking to a centre (a point). The animation ``Extensive
abstraction'' shows the same three series in motion.}
\end{figure}

Important modifications in our logical procedure arise because the
surfaces, lines and points determined by geometrical inclusion-serial
classes do not necessarily lie inside {[}the members of the series{]}.
For example, if in the first case we take only the halves of the
cylinders on one side of the central cross-section, the new geometrical
series still defines that common section, which now lies on the surface
of every member of the series. Likewise, in the second case, we can cut
all the cylinders in half lengthwise by a plane through the common axis.
Taking the halves on one side of the plane, we obtain a new geometrical
series that determines the same line as the whole cylinders do.
Likewise, we can divide all the concentric spheres in two by a common
diametral plane.

\emph{Prop. 2.} It follows immediately from the definitions of indiv(T)
and geom`T that there cannot be two different T-indivisibles belonging
to the same T-serial class. Consequently, a T-serial geometrical class
\emph{either} has a \emph{single} T-indivisible forming its last term,
\emph{or} is such that no σ-object is T-included in {[}all of{]} its
terms.

\textbf{{[}p.~445{]}} We now wish to be able to divide the set geom`T
into classes, according as the convergence is towards a ``material
T-point'', a ``material T-line'' or a ``material T-surface''. In other
words, we wish to distinguish punctual, linear and superficial T-serial
geometrical classes from one another. The only class essential for later
geometrical developments is the set converging to points.

If two T-serial classes α and β are such that α ⊂ T``β, then α is said
to ``cover β with respect to T'' or, more briefly, to ``T-cover β''. Let
T\textsubscript{c} stand for the relation of T-covering, so that ``αT\textsubscript{c}β'' means that
α and β are T-serial classes and that every member of α has the relation
T to some member of β. In symbols the definition becomes:

\fitmath{\mathrm{T}_c = \hat{\alpha}\hat{\beta}\,\big\{\, \alpha, \beta \in \text{ser}\text{‘}\mathrm{T} \,.\, \alpha \subset \mathrm{T}\text{“}\beta \,\big\} \quad \text{Df.}}

If T is transitive and β is a T-serial class, then if x T-includes any
member y of β, it T-includes every member of β that follows y in the
T-order. So when αT\textsubscript{c}β, the ``far end'' of β in the T-order is
T-included by the members of α.

\emph{Prop. 3.} If T is transitive, α and β are T-serial classes, α is
geometrical and αT\textsubscript{c}β, then β is geometrical. The proof is evident.

Two T-serial classes α and β are said to be ``T-equal'' when each
T-covers the other, that is, when αT\textsubscript{c}β and βT\textsubscript{c}α. This relation is
denoted by T\textsubscript{eq}. In symbols:

\fitmath{\mathrm{T}_{eq} = \mathrm{T}_c \mathbin{\dot\cap} \breve{\mathrm{T}}_c}

Clearly every T-serial class T-covers itself.

The class of T-serial classes that are T-equal to a class α is called
the T-equal class of α. In symbols, ``the T-equal class of α'' is
written

\fitmath{\overrightarrow{\mathrm{T}_{eq}}\text{‘}\alpha}

\emph{Prop. 4.} Clearly, if T is transitive and Ident Hyp T holds, T\textsubscript{eq}
is reflexive, transitive and symmetrical.

\emph{Prop. 5.} If T is transitive and α is a member of geom`T, then if
βT\textsubscript{eq}α, β is also a member of geom`T.

\emph{Prop. 6.} If T is transitive, αT\textsubscript{eq}β and βT\textsubscript{c}γ, then αT\textsubscript{c}γ.

\textbf{{[}p.~446{]}} \emph{Prop. 7.} If T is transitive, αT\textsubscript{eq}β,
γT\textsubscript{eq}δ and αT\textsubscript{c}γ, then βT\textsubscript{c}δ [printed βT\textsubscript{eq}δ; T\textsubscript{c} must be meant, as Hurley also notes].

\emph{Prop. 8.} If T is transitive, Indiscern Hyp T holds, and α and β
are members of geom`T: if α and β have the same T-indivisible, then
αT\textsubscript{eq}β. Hence, conversely, if αT\textsubscript{eq}β and α converges to a
T-indivisible, then β converges to the same T-indivisible.

The relation of the theory of T-equal geometrical T-serial classes to
the theory of apparent space becomes clear when we consider apparent
areas drawn on one and the same surface. Consider (fig.~1) the
geometrical inclusion-serial class formed by the set of concentric
circles a, b, c, \ldots{} with centre M, which we shall suppose is not
an inclusion-indivisible apparent element. Consider also the geometrical
inclusion-serial class of the concentric squares p, q, \ldots{} with the
same centre M and parallel sides. Then naturally the two geometrical
serial classes are inclusion-equal. Likewise, examples can be found of
two geometrical inclusion-serial classes of apparent areas converging to
the same line segment as limit.

\begin{figure}
\centering
\includegraphics[width=0.55\textwidth,height=\textheight]{fig_1_circles_squares.png}
\caption{\emph{Figure 1 (redrawn).} Concentric circles a, b, c and
concentric squares p, q about the centre M. Each square contains a
smaller circle and each circle contains a smaller square, so each series
covers the other: they are T-equal.}
\end{figure}

Likewise, it is easy to see that a geometrical inclusion-serial class of
areas that ``converge to a line'' as limit can inclusion-cover a
geometrical inclusion-serial class of areas that ``converge to a point''
as limit, but not conversely.

Better still, two geometrical inclusion-serial classes of areas drawn on
the same surface that converge to the same point in the \emph{interior}
of the areas are necessarily inclusion-equal. But if the point is on a
boundary line common to all the areas of one (or both) of the
geometrical classes, this is not necessarily so.

It will be convenient to construct the general theory of the development
of a T-space so that it applies immediately to one particular conception
of apparent objects. Slight variations in the procedure can easily be
introduced to adapt the theory to similar views.

\textbf{{[}p.~447{]}} Some further remarks will therefore be made about
apparent objects, to explain our intentions in the later definitions of
T-space.

Apparent objects are perceived as \emph{areas}, not necessarily as
planes. The interior of these objects is conceived, but immediate
apprehension is always the perception of a surface-object. Insofar as
points are directly perceived, it must be through the perception of an
indivisible point-area. Hence, if the relations of two surface-objects
are \emph{perceived} as exactly defined by a geometrical point, then an
indivisible point-area is perceived as the point that defines this
relation.

In certain cases lines of division (for example, where the colour
changes abruptly) are perceived. If a single apparent space {[}area{]}
includes another, then both necessarily lie on the surface of the same
(conceived) volume-object. A geometrical inclusion-series of areas can
``converge'' to a point or line either (i) in the interior of every
member of the series, or (ii) on the boundary of every member that
follows a given member of the series, provided the common boundary is
one of the particular lines that are perceived.

In the second case, if the successive boundaries (1, 2, 3, \ldots)
(cf.~fig.~2) all end at the same point, then by the rule stated above
the exact determination by the point A will be taken to be due to an
indivisible point-area perceived at A. The series, if it is
``geometrical'', must then end with the indivisible point-area A and, by
Prop. 8, be T-equal to every other geometrical series every member of
which includes A.

\begin{figure}
\centering
\includegraphics[width=0.55\textwidth,height=\textheight]{fig_2_fixed_end.png}
\caption{\emph{Figure 2 (redrawn).} Nested regions 1, 2, 3 whose
boundaries share an arc that always ends at the same point A. P and P′
mark points on the shared arc.}
\end{figure}

It follows that a geometrical series cannot have its common boundary
terminated at two fixed points, one at each end. For the series would
then possess two indivisibles.

But the second case is compatible with the absence of an indivisible
point, for (cf.~fig.~3) the common parts of the boundaries can shrink
continually, approaching as limit either a line segment or a point. Such
a geometrical series may possess no indivisible point. The basis of this
reasoning is \textbf{{[}p.~448{]}} that geometrical points or lines are
not given in perception but are the result of the \emph{concept} of a
geometrical series. The areas containing one another are not exactly
defined in perception by the homogeneous parts of the surfaces; they
exist only as \emph{possibilities} of subdivision. There are (or,
according to the logical theory developed here, there may be)
exceptional points and lines that are objects of perception. Hence the
possibility of definite common boundaries for all the areas of a series.
But when the law of convergence requires a definite point or a definite
line in its definition, that point or line must be a perceived point or
a perceived line; consequently the perceived point must be a perceived
indivisible point-area. Apart from these exceptional cases, which our
reasoning covers, convergence takes place essentially towards a
\emph{determinate} point or a \emph{determinate} line in the interior of
each member of the series.

\begin{figure}
\centering
\includegraphics[width=0.55\textwidth,height=\textheight]{fig_3_shrinking_both_ends.png}
\caption{\emph{Figure 3 (redrawn).} Nested regions 1, 2, 3 whose shared
boundary pieces AB, A′B′, \ldots{} shrink without any fixed endpoint.}
\end{figure}

Referring to figure 4, note that the same point P (or line) can be the
locus of convergence of two geometrical inclusion-series of which one
does not ``cover'' the other. The point P is the locus of convergence of
the semicircles 1, 2, 3, \ldots{} and a, b, c, \ldots{} and of the
complete circles. Our general reasoning must allow for this possibility.

\begin{figure}
\centering
\includegraphics[width=0.7\textwidth,height=\textheight]{fig_4_half_discs.png}
\caption{\emph{Figure 4 (redrawn).} Concentric circles about P, cut by a
line through P. The upper half-discs 1, 2, 3 and the lower half-discs a,
b, c both converge to P, but neither series covers the other. The
complete discs cover both.}
\end{figure}

The general result of the theory is that, although a point is (in
exceptional cases) directly perceived, it is in general simply the
concept of the possibility of series of subdivisions. The same holds for
a line or a line segment.

\hypertarget{commentary-5}{%
\subsection{Commentary}\label{commentary-5}}

\textbf{Chains and abstractive classes.} A T-serial class is a non-empty
chain: any two members are comparable. A \emph{geometrical} class is a
chain whose members have no common part, except possibly a single
indivisible at the bottom. These are the ancestors of the ``abstractive
sets'' of the \emph{Enquiry} and \emph{The Concept of Nature}.

\textbf{Covering is filter inclusion.} α covers β when every member of α
includes some member of β. Write ↑α for everything that includes some
member of α. Then:

\fitmath{\alpha\,\mathrm{T}_c\,\beta \iff {\uparrow}\alpha \subseteq {\uparrow}\beta \qquad\qquad \alpha\,\mathrm{T}_{eq}\,\beta \iff {\uparrow}\alpha = {\uparrow}\beta}

So T-equality says two shrinking series generate the same filter of
regions. The circles and squares of Figure 1 are two bases of one
neighbourhood filter. This is the exact bridge to modern point-free
topology, where points of a locale or a contact algebra are recovered as
special filters of regions.

\textbf{The direction of covering.} A series shrinking to a line covers
one shrinking to a point on that line, but not conversely. The
point-series is ``further down'': its filter is larger. Points are
therefore the series that cover nothing except equals. That observation
drives section VII.

\textbf{The boundary problem returns.} Figure 4 is the crux. Upper
half-discs, lower half-discs and full discs all shrink to P, but the two
half-disc series do not cover each other. Shrinking series alone cannot
say they all mean the same point. Some further relation is needed to
glue them. Whitehead supplies it in section VII with ``T-connection''
and Frege's ancestral.

\textbf{Perception at the edges.} The talk of perceived ``indivisible
point-areas'' (fig.~2) answers the worry that perception gives us
\emph{minima sensibilia}. Whitehead treats them as exceptional
indivisibles, and the general case still needs no perceived points.

\hypertarget{vii.-material-t-points-and-material-t-segments}{%
\section{VII. Material T-points and material
T-segments}\label{vii.-material-t-points-and-material-t-segments}}

\hypertarget{translation-6}{%
\subsection{Translation}\label{translation-6}}

We are now in a position to define the method for picking out, among the
members of geom`T, those that ``converge to \textbf{{[}p.~449{]}}
points'' and those that ``converge to line segments''. The first set
will be denoted by geom₁`T and the second by geom₂`T. The definitions
must be made solely by logical definitions bearing on T, without the
help of any new fundamental idea; that is, our geometry must be founded
on the fundamental notion of T-inclusion. We distinguish in geom`T three
successive grades of decreasing simplicity, which we shall call the set
of ``first elements of geom`T'', the set of ``second elements of
geom`T'', and the ``residue of geom`T''. A more general method,
involving fewer postulates, is set out further on.

The set of ``first elements of geom`T'', symbolised by prm₁`T, is the
set of T-serial geometrical classes that are T-equal to every T-serial
geometrical class they T-cover. In symbols:

\fitmath{\text{prm}_1\text{‘}\mathrm{T} = \hat{\alpha}\,\big\{\, \alpha \in \text{geom}\text{‘}\mathrm{T} \;:\; \alpha\mathrm{T}_c\beta \,.\supset_\beta.\, \beta\mathrm{T}_c\alpha \,\big\} \quad \text{Df.}}

In the application to apparent space indicated earlier (where xTy means
that x and y are apparent areas and x includes y), prm₁`T will include
every T-serial geometrical class of areas that includes an indivisible
point-area, and also every T-serial geometrical class of areas that
converges to a point P on one side of a given line through P. It is
evident from the figure that two T-serial geometrical classes α and β of
this type, one of which T-covers the other, must be T-equal.

\begin{figure}
\centering
\includegraphics[width=0.55\textwidth,height=\textheight]{fig_5_one_side.png}
\caption{\emph{Figure 5 (redrawn).} Two series α and β (with a member
β′) of nested regions on one side of a line, shrinking to a point P on
that line. Whichever covers the other, they are T-equal.}
\end{figure}

The set of ``second elements of geom`T'', symbolised by prm₂`T, is the
set of T-serial geometrical classes that are T-equal to every member of
geom`T outside prm₁`T that they T-cover. In symbols:

\fitmath{\text{prm}_2\text{‘}\mathrm{T} = \hat{\alpha}\,\big\{\, \alpha \in \text{geom}\text{‘}\mathrm{T} \;:\; \alpha\mathrm{T}_c\beta \,.\, \beta \mathrel{\sim\!\in} \text{prm}_1\text{‘}\mathrm{T} \,.\supset_\beta.\, \beta\mathrm{T}_c\alpha \,\big\} \quad \text{Df.}}

Applied to apparent space, the class prm₂`T will include every T-serial
geometrical class of areas that converges to a point in the interior of
the areas.

\textbf{{[}p.~450{]}} The residue of geom`T will comprise the rest of
geom`T. In the application just described, the residue consists of
T-serial geometrical classes of areas that converge to line segments.
These T-serial classes of apparent areas can have none of the quality of
the ``elements'' defined above. Indeed, any class converging to AB can
T-cover any class converging to CD (cf.~the figure opposite). But the
relation is not reciprocal.

\begin{figure}
\centering
\includegraphics[width=0.85\textwidth,height=\textheight]{fig_6_segments.png}
\caption{\emph{Figure 6 (redrawn).} A segment AB containing a shorter
segment CD. A series converging to AB covers any series converging to
CD, but not conversely.}
\end{figure}

Thus geom₁`T is the sum of the two sets prm₁`T and prm₂`T, and geom₂`T
is the rest of geom`T. In symbols:

\fitmath{\text{geom}_1\text{‘}\mathrm{T} = \text{prm}_1\text{‘}\mathrm{T} \cup \text{prm}_2\text{‘}\mathrm{T} \quad \text{Df.} \qquad\qquad \text{geom}_2\text{‘}\mathrm{T} = \text{geom}\text{‘}\mathrm{T} - \text{geom}_1\text{‘}\mathrm{T} \quad \text{Df.}}

We now have to group together those members of geom₁`T that ``converge''
to the same point. Since the concept of a point did not appear as a
fundamental idea in the definition of geom₁`T (but only when we
explained the possible meanings in words), such a group can be taken to
be the geometrical point itself. No other entity is needed. So a
material T-point is a group of members of geom₁`T that converge to the
same point, and we show how this idea admits of a purely logical
definition.

Two members α and β of geom₁`T will be called T-connected if, x being
any member of α and y any member of β, there exist one or more σ-objects
to which x and y both have the relation T. The relation of T-connection
is denoted by T\textsubscript{cn}. In symbols:

\fitmath{\mathrm{T}_{cn} = \hat{\alpha}\hat{\beta}\,\big\{\, \alpha, \beta \in \text{geom}_1\text{‘}\mathrm{T} \;:\; x \in \alpha \,.\, y \in \beta \,.\supset_{x,y}.\, \exists!\; \overleftarrow{\mathrm{T}}\text{‘}x \cap \overleftarrow{\mathrm{T}}\text{‘}y \,\big\} \quad \text{Df.}}

Clearly ``α T\textsubscript{cn} β'' and ``β T\textsubscript{cn} α'' are equivalent propositions;
that is, T\textsubscript{cn} = \ensuremath{\breve{\mathrm{T}}}\_cn. Now, following Frege's definition of the
``ancestral relation'' corresponding to a relation R (cf.~\emph{Princ.
Math.}, vol.~I, ∗20 {[}sic; the ancestral is defined at ∗90{]}), if R∗
denotes this relation, then ``u R∗ v'' means that some chain of elements
z₁, z₂, \ldots{} zₙ can be found such that

\fitmath{u R z_1 \,.\, z_1 R z_2 \,.\,\ldots\,.\, z_n R v}

\textbf{{[}p.~451{]}} So, by this definition, if u is any member of the
field of R, we have u R∗ u. Applying this to T\textsubscript{cn}, we see that

\fitmath{\alpha\,(\mathrm{T}_{cn})_*\,\beta}

means that α and β are linked by a chain of members of geom₁`T, each
T-connected to the next, and are themselves members of geom₁`T.

A ``material T-point'' will be defined as the set of members of geom₁`T
that are linked to a given member of geom₁`T by a chain of T-connected
members of geom₁`T. The class of ``material T-points'' will be denoted
by Pt(T). In symbols:

\fitmath{\text{Pt}(\mathrm{T}) = \hat{\pi}\,\big\{\, (\exists\alpha) \,.\, \alpha \in \text{geom}_1\text{‘}\mathrm{T} \,.\, \pi = \overrightarrow{(\mathrm{T}_{cn})_*}\text{‘}\alpha \,\big\} \quad \text{Df.}}

This can be abbreviated to:

\fitmath{\text{Pt}(\mathrm{T}) = \overrightarrow{(\mathrm{T}_{cn})_*}\text{“}\,\text{geom}_1\text{‘}\mathrm{T}}

To explain this definition, note that π = \ensuremath{\overrightarrow{(\mathrm{T}_{cn})_*}}'α is an abbreviation
of:

\fitmath{\pi = \hat{\beta}\,\big\{\, \beta\,(\mathrm{T}_{cn})_*\,\alpha \,\big\}}

Applying this definition to apparent areas, it is easy to see that two
T-serial geometrical classes of areas that each converge to a point and
are T-connected must converge to the same point. Likewise, two T-serial
geometrical classes that converge to the same point must be linked by a
chain of T-connected T-serial geometrical classes.

A material T-point will be called T-incident in a member of geom₂`T when
the member of geom₂`T T-covers a member of the point.

Two members of geom₂`T converge to the same material T-segment when the
same set of material T-points is incident in both. The class of
``material T-segments'' is denoted by segm(T), and any one of its
members consists of the set of members of geom₂`T that have the same
material T-points incident in them as a given member of geom₂`T.

\textbf{{[}p.~452{]}} Hence a material T-point (π) will be called
``T-incident in a material T-segment (ρ)'' when ρ ⊂ T\textsubscript{c}``π.

It will be noted that the property of being without parts or magnitude,
which is the Euclidean definition of a point, is represented here by the
quality of ``elementarity'' that belongs to every T-serial geometrical
class converging to a point, that is, to every class that is a member of
a point.

If our aim is to construct a T-space that can be identified with the
space of the physical world, the σ-objects will naturally be conceived
as three-dimensional. Likewise, in this hypothetical world it does not
seem likely that there will be any advantage in keeping the idea of
physical objects with a common surface. It follows that a geometrical
inclusion-serial class of physical objects can always be conceived as
converging to a point, a line segment, or an area that lies entirely in
the interior of every object of the class. The class prm₁`T defined
above can therefore be identified with all the classes of physical
objects that converge to points. The class prm₂`T will necessarily be
null.

So the class geom₁`T is the class prm₁`T, and the class of material
T-points, namely Pt(T), is defined as before.

There is in reality no difference between these theories of points for
apparent areas and for physical objects conceived as volumes. In both
cases

\fitmath{\text{geom}_1\text{‘}\mathrm{T} = \text{prm}_1\text{‘}\mathrm{T} \cup \text{prm}_2\text{‘}\mathrm{T}}

But in the physical world, as conceived above, prm₂`T = Λ, and in the
apparent world ∃! prm₂`T. So in both cases prm₃`T = Λ.

Apart from the other geometrical axioms concerning the rectilinear
relations between points, the hypotheses about the relation T required
for this relational {[}printed ``relativiste''{]} theory of material
T-points, whether applied to the apparent world or to the physical
world, are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Hypothesis
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(i) & C`T ⊂ \ensuremath{\breve{\mathrm{D}}}'ṡ`σ & T relates only σ-objects \\
(ii) & Ident Hyp T & T is reflexive \\
(iii) & Trans Hyp T & T is transitive \\
(iv) & Indiscern Hyp T & T is antisymmetric \\
(v) & ∃! geom₁`T & some series converges to a point \\
(vi) & α ∈ geom`T − geom₁`T . ⊃\textsubscript{α} . (∃β) . αT\textsubscript{c}β . ∼(βT\textsubscript{c}α) & every
non-elementary series covers a strictly lower one \\
\end{longtable}

\textbf{{[}p.~453{]}} If we substitute Eσ for T, conditions (i), (ii)
and (iii) are necessarily fulfilled. Moreover, we can dispense with (vi)
by rearranging our definitions so as to be entirely free of the rather
special assumptions about the boundaries of apparent objects in physics,
which were introduced to simplify the explanation.

Let the T-residue of a set ρ of T-serial classes consist of every member
of ρ that T-covers some member of ρ not T-equal to itself. Denote the
T-residue of ρ by Res(T)'ρ. In symbols:

\fitmath{\text{Res}(\mathrm{T}) = \hat{\tau}\hat{\rho}\,\big\{\, \alpha \in \tau \,.\equiv_\alpha.\, \alpha \in \rho \cap \mathrm{T}_c\text{“}(\rho - \overrightarrow{\mathrm{T}_{eq}}\text{‘}\alpha) \,\big\} \quad \text{Df.}}

It follows (\emph{Princ. Math.}, vol.~I, ∗30) that:

\fitmath{\text{Res}(\mathrm{T})\text{‘}\rho = \hat{\alpha}\,\big\{\, \alpha \in \rho \cap \mathrm{T}_c\text{“}(\rho - \overrightarrow{\mathrm{T}_{eq}}\text{‘}\alpha) \,\big\}}

Hence ``ξ \{Res(T)\}∗ ρ'' asserts that ξ is either ρ, or the T-residue
of ρ, or the T-residue of the T-residue of ρ, or the T-residue of the
T-residue of the T-residue of ρ, and so on.

So (cf.~\emph{Princ. Math.}, vol.~I, ∗40) the class

\fitmath{p\text{‘}\,\overrightarrow{\{\text{Res}(\mathrm{T})\}_*}\text{‘}\rho}

is the part of ρ that is contained in every successive T-residue. Hence

\fitmath{\rho - p\text{‘}\,\overrightarrow{\{\text{Res}(\mathrm{T})\}_*}\text{‘}\rho}

is the part of ρ that disappears at successive stages, and which
consequently has the quality of elementarity.

\fitmath{\text{geom}_1\text{‘}\mathrm{T} = \text{geom}\text{‘}\mathrm{T} - p\text{‘}\,\overrightarrow{\{\text{Res}(\mathrm{T})\}_*}\text{‘}\rho \quad \text{Df.}}

{[}Here ρ is evidently to be read as geom`T.{]} We then proceed as
before to the definition of Pt(T).

Hypothesis (vi) above can now be proved. So for Eσ, if it is substituted
for T, we make only the two hypotheses

\fitmath{\text{Indiscern Hyp } \mathrm{E}_\sigma \qquad\text{and}\qquad \exists!\,\text{geom}_1\text{‘}\mathrm{E}_\sigma}

\textbf{{[}p.~454{]}} The theory of the definition of ideal T-points and
of straight lines is the subject of a separate memoir, which I hope to
publish soon.

The relation of ``occupation'' is now definable. A σ-object x
``occupies'' an ideal T-point when there is a material T-point
correlated with the ideal T-point and x is a member of one of the
T-serial geometrical classes that make up the material T-point.

\begin{flushright}
A. N. Whitehead, F.R.S.\\
University College, London.
\end{flushright}

\hypertarget{commentary-6}{%
\subsection{Commentary}\label{commentary-6}}

\textbf{Points as the bottom of the covering order.} Covering preorders
the shrinking series, and T-equality makes it a partial order.
Point-series are the ones at the bottom: they cover nothing except
equals (prm₁). On a surface with perceived boundary lines there is one
more layer. A disc series shrinking to an interior point covers the
half-disc series on each side of any line through that point, and these
are not equal to it. So interior-point series are ``second elements''
(prm₂). Segment-series never bottom out, because every segment contains
smaller segments (Figure 6).

\textbf{A hidden assumption.} The claim that half-disc series are
``first elements'' depends on Whitehead's model of apparent space, where
regions meet only along \emph{perceived} lines. Allow arbitrary regions
and a half-disc series would cover a series of quarter-discs (wedges) at
P that is not equal to it, so it would not be a first element. With
arbitrary regions the grading into prm₁, prm₂, \ldots{} has no fixed
depth. The residue construction at the end of the section is what
removes this dependence.

\textbf{Gluing with Frege's ancestral.} Elementarity alone cannot say
that upper half-discs, lower half-discs and full discs all mean the same
point (Figure 4). T-connection requires that \emph{every} member of one
series overlaps \emph{every} member of the other. That forces both
series down to the same place, because series shrinking to different
points eventually contain disjoint regions. But the two half-disc series
only share a boundary line, so they are not connected. They are linked
through the full-disc series. Taking the ancestral (chains of
connection) closes this gap, and the resulting class \emph{is} the
point. Figure B and the animation ``A point as a class of series'' show
this.

\begin{figure}
\centering
\includegraphics[width=0.9\textwidth,height=\textheight]{fig_B_connection_chain.png}
\caption{\emph{Figure B (new).} Upper half-discs and lower half-discs
are not T-connected, but each is T-connected to the full discs. The
chain makes all three one material point.}
\end{figure}

\textbf{Segments by incidence.} A segment is the class of segment-series
with the same incident points. Lines and straightness are deferred to
the promised memoir.

\textbf{Physical space is simpler.} If physical objects never share a
surface, every convergence happens in the interior. prm₂ is then empty,
and the only point-series are the first elements. All the complications
about boundaries belong to \emph{apparent} space, where perception gives
us lines of colour change.

\textbf{The residue construction.} The final rearrangement removes,
stage by stage, every series that covers nothing strictly lower. What
eventually drops out is elementary, and what never drops out is linear
or larger. As an analogy of mine, not Whitehead's, it resembles the
Cantor--Bendixson derivative, which strips isolated points from a set in
stages. With Eσ for T, the whole construction needs only two
assumptions: the identity of indiscernibles, and that at least one
series converges to a point.

\textbf{Afterlife.} Many of these ideas reappear in the \emph{Enquiry}
(1919) and \emph{The Concept of Nature} (1920): shrinking series become
``abstractive sets'', covering and equality keep their names, and the
``first elements'' are the ancestors of the \emph{Enquiry}'s ``primes''.
The big change is the base: from 1919 the regions are \emph{events}, so
the same construction yields event-particles in four dimensions. In
\emph{Process and Reality} (1929) the primitive becomes ``extensive
connection'', the route to Clarke's calculus and RCC. Gruszczyński's
``\href{https://arxiv.org/abs/2103.14446}{Mathematical methods in
region-based theories of space: the case of Whitehead points}'' shows
that, with modern duality theory, the abstractive construction yields
genuine topological points.

\textbf{The address.} ``University College, London'' was probably
Whitehead's post when he read the paper in 1914; by 1916 he was at
Imperial College.

\hypertarget{comparison-with-hurley}{%
\section{Comparison with Hurley's translation}\label{comparison-with-hurley}}

This translation was checked against Hurley's (1978) after it was made.
The check led to four corrections here, now marked in the text: the
superscript α in the two transitivity formulas (§§IV--V), the misprinted
consequent of Prop.~7 (§VI), the bracketed ``[directly]'' (§II), and a
clause restored in §VII. The table lists the other places where the two
translations read the French differently, with the reading adopted here.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.56\textwidth}@{}}
\toprule
Place & French (1916) & Difference and reading adopted \\
\midrule
\endhead
§II, p.~428 & « Aucune position \ldots{} une position » & Read as ``portion'' and marked; Hurley keeps ``position''. \\
§II, p.~426 & « en dehors des temps différents » & ``over and above'' the private times; Hurley has the common time independent of them. \\
§II, p.~428 & « matière » & ``matter''; Hurley uses ``mass''. \\
§III, p.~430 & « c'est de la Physique » & ``it is physics''; Hurley makes geometry part of physics. \\
§IV, p.~435 & « peut n'être jamais donné » & ``may never be given'' (possibly never); Hurley's ``can never'' makes it impossible. \\
§IV, p.~435 & « toutes ses parties perçues » & ``all its perceived parts''; Hurley has a ``whole'' of them. \\
§V, p.~441 & « il est souvent indifférent de spécifier » & ``often immaterial''; Hurley's ``often necessary'' reverses the sense. \\
§VI, p.~443 & « est-il désirable d'admettre \ldots{} ? » & Kept as a question; Hurley renders it as an assertion. \\
§VI, p.~447 & « peut ne posséder aucun point-indivisible » & ``may possess no'' indivisible point; Hurley's ``cannot possess any'' is stronger than the French. \\
§VI, p.~448 & « à l'intérieur de chaque membre » & Convergence ``in the interior''; Hurley has ``from the interior''. \\
§VII, p.~450 & « Princ.\ math., vol.~I, *20 » & Marked [sic], since the ancestral is at *90; Hurley corrects it silently. \\
§§III, VII & « relativiste » (three times) & Both read ``relational''; here the slip is marked. \\
\bottomrule
\end{longtable}
}

Hurley also renders « monde-σ » as ``σ-universe'' where this translation
has ``σ-world'', and he writes ``geometric'' where this translation has
``geometrical''. Neither choice changes the sense.

\hypertarget{glossary}{%
\section{Glossary}\label{glossary}}

Whitehead's technical terms in the order they appear, with the 1916
French, the symbol, and a modern equivalent. The modern column is my
gloss.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
English (this translation)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
French (1916)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Modern equivalent
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
immediate / complete apparent space & espace apparent immédiat / complet
& & private perceptual space / shared common-sense space \\
physical space; abstract space & espace physique; espace abstrait & &
space of physics; pure geometry \\
σ-world; base class & monde-σ; classe-base & σ & a relational structure
and its family of relations \\
σ-object & objet-σ & \ensuremath{\breve{\mathrm{D}}}'ṡ`σ & an individual, a region \\
component & composant & & a heterogeneous constituent, not a part \\
spatial part; homogeneous part & partie spatiale; partie homogène & &
mereological part \\
σ-inclusion; σ-part & inclusion-σ; partie-σ & Eσ & the order induced by
σ: b ⊑ a iff everything related to b is related to a \\
indiscernibility hypothesis & Indiscern. Hyp. & & antisymmetry
(Leibniz) \\
divisibility hypothesis & hypothèse-divisibilité & & atomlessness
(``gunk'') \\
σ-indivisible; T-indivisible & indivisible-σ; indivisible-T & indiv(σ),
indiv(T) & atom \\
Ident / Trans / Indiscern Hyp T & & & reflexive / transitive /
antisymmetric \\
material T-point, -line, -surface & point-T matériel, etc. & & occupied
point, line, surface \\
ideal point & point idéal & & point of complete (also empty) space \\
T-serial class & classe sérielle-T & ser`T & non-empty chain \\
T-serial geometrical class & classe géométrique sérielle-T & geom`T &
chain with no common part except an atom (``abstractive set'' from
1919) \\
to T-cover & couvrir-T & T\textsubscript{c} & the filter generated by α is inside that
generated by β \\
T-equal & égal-T & T\textsubscript{eq} & generate the same filter \\
first / second elements & premiers / seconds éléments & prm₁`T, prm₂`T &
minimal series under covering, in two grades \\
residue & résidu; reste-T & Res(T) & series that cover something
strictly lower \\
elementarity & élémentarité & & the point-free stand-in for ``without
parts or magnitude'' \\
T-connected & connexes-T & T\textsubscript{cn} & every member of one overlaps every
member of the other \\
ancestral & relation ancestrale & R∗ & reflexive--transitive closure
(Frege) \\
material T-point & point-T matériel & Pt(T) & class of point-series
linked by chains of connection \\
material T-segment; T-incident & segment-T matériel; incident-T &
segm(T) & class of segment-series with the same points; point lies on
segment \\
occupy & occuper & & an object belongs to a series in the point \\
\end{longtable}

\hypertarget{animations-and-sources}{%
\section{Animations and sources}\label{animations-and-sources}}

Two short MP4 animations accompany this translation. They are delivered
as separate files.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Extensive abstraction}
  (\texttt{whitehead\_extensive\_abstraction.mp4}). Section VI's three
  examples in motion: cylinders shortening to a cross-section, cylinders
  thinning to an axis, and spheres shrinking to a centre. It ends with
  the half-cylinders whose limit lies on their boundary.
\item
  \textbf{A point as a class of series}
  (\texttt{whitehead\_point\_as\_class.mp4}). Sections VI--VII. Circles
  and squares cover each other and so are T-equal (Figure 1). Then upper
  half-discs, lower half-discs and full discs all shrink to P, but the
  half-disc series do not cover each other (Figure 4). Finally,
  T-connection and Frege's ancestral chain the three series into one
  material point.
\end{enumerate}

\textbf{Sources}

\begin{itemize}
\tightlist
\item
  A. N. Whitehead, ``La théorie relationniste de l'espace'', \emph{Revue
  de métaphysique et de morale} 23 (1916), pp.~423--454. Translated from
  a scan of the journal (the volume is also at the
  \href{https://archive.org/details/revuedemtaphys23pariuoft}{Internet
  Archive}; record at the
  \href{https://wrl.whiteheadresearch.org/items/show/2137}{Whitehead
  Research Library}).
\item
  Patrick J. Hurley, \emph{Whitehead's Relational Theory of Space: Text,
  Translation, and Commentary} (University of San Diego, 1978): the French
  text, an English translation and a commentary; source for the date and
  occasion of the lecture and for Lowe's conjecture about the French
  translator.
\item
  Patrick J. Hurley,
  ``\href{https://www.religion-online.org/?p=8250}{Russell, Poincaré,
  and Whitehead's `Relational Theory of Space'}'', \emph{Process
  Studies}: on the paper's history and the lost English original.
\item
  Bowman L. Clarke,
  ``\href{https://projecteuclid.org/download/pdfview_1/euclid.ndjfl/1093883455}{A
  Calculus of Individuals Based on Connection}'', \emph{Notre Dame
  Journal of Formal Logic} 22 (1981).
\item
  Rafał Gruszczyński,
  ``\href{https://arxiv.org/abs/2103.14446}{Mathematical methods in
  region-based theories of space: the case of Whitehead points}''
  (2021).
\item
  Whitehead and Russell, \emph{Principia Mathematica}, vols. I--II
  (1910--12), for the notation. Cited from memory, not consulted.
\end{itemize}

\end{document}